\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and third paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\R}{\mathbb R}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\wh}{\widehat}
\newcommand{\scal}[2]{\langle #1,#2\rangle}
\newcommand{\ky}[1]{\lVert #1\rVert_{(k)}}
\newcommand{\wmaj}{\prec_{\mathrm w}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\title[CGI 103 --- The one-sided jump for Schatten Mazur maps]{CGI 103 --- Sharp Bounds for Schatten Mazur Maps and the One-Sided Jump at the Identity}
\hypersetup{pdftitle={CGI 103 — Sharp Bounds for Schatten Mazur Maps and the One-Sided Jump at the Identity}}
\begin{document}
\begin{abstract}
For the Mazur map \(U|A|\mapsto U|A|^{p/q}\) between Schatten unit
balls, the optimal Lipschitz constant as \(p/q\) decreases to one
differs by \(o(1)\) from the norm of deleting one matrix corner
on \(S_p\), uniformly in the exponents. This norm exceeds one for
\(p\ne2\) and equals \(1.0375410061\ldots\) for \(p=4\) and \(4/3\).
The optimal H\"older constant tends uniformly to one from the other side.
For \(p>q\) the scalar constant \(p/q\) is sharp if \(p\ge2q\) or
\(q\le2\le p\). It fails for \(p=4\) and \(40/11\le q<4\), already
in size two. For \(p<q\) and \(1/p+1/q\le1\) we obtain the sharp
H\"older constant \(2^{1-p/q}\) with bounds on all initial sums
of singular-value powers and characterize equality in the full sum
for finite matrices when \(q<2p\). The scalar bound fails at
\(q=10p/7\) for \(1\le p\le21/20\).
\end{abstract}
\maketitle

\section{The constants and their one-sided limits}

Deleting one entry of a Gaussian integer matrix can increase its
Schatten four-norm. Let $P=\operatorname{diag}(0,1)$ and $Q_PX=X-PXP$. Consider
\[
 Z=\mat{3}{i}{-i}{-1},\qquad Q_PZ=\mat{3}{i}{-i}{0}.
\]
Their squares have diagonals $(10,2)$ and $(10,1)$, respectively. The
upper off-diagonal entry changes from $2i$ to $3i$. Consequently
\[
 \|Z\|_4^4=100+4+8=112,\qquad
 \|Q_PZ\|_4^4=100+1+18=119.
\]
The factor in norm is \((119/112)^{1/4}=1.01527\ldots\).

The same deletion occurs in the limiting derivative of a singular-value
power at a matrix with a kernel. Replace each singular value \(s\) by
\(s^{4/q}\), keeping its singular vectors. At \(q=4\) this is the
identity, with constant \(1\). As \(q\) increases to four from below,
the optimal Lipschitz constant tends to \(1.0375410061\ldots\),
the largest possible corner-deletion factor over all block sizes.
For \(q>4\) the optimal H\"older constant is \(2^{1-4/q}\) and tends
to \(1\) as \(q\) decreases to four. The jump concerns optimal
bounds over all input pairs. Each fixed matrix converges to itself
under these powers.

For a rectangular complex matrix \(A=U|A|\) in polar form set
\[
 P_\theta(A)=U|A|^\theta,\qquad
 \phi_\theta(x)=\sgn(x)|x|^\theta\quad(x\in\R),\qquad \theta>0,
\]
with value zero at zero. Write \(s_i(A)\) for the singular values
in decreasing order, counted with multiplicity. We use the
unnormalized Schatten norms \(\|A\|_p=(\sum_i s_i(A)^p)^{1/p}\)
and the operator norm \(\|A\|_\infty\). For \(1\le p,q<\infty\)
the Mazur map \(M_{p,q}=P_{p/q}\) carries the unit ball of \(S_p\)
onto that of \(S_q\). Let
\begin{align*}
 H_{p,q}&=\sup_{A\ne B}
 \frac{\|M_{p,q}(A)-M_{p,q}(B)\|_q}{\|A-B\|_p^{p/q}}
 &&(p<q),\\
 L_{p,q}&=\sup_{A\ne B}
 \frac{\|M_{p,q}(A)-M_{p,q}(B)\|_q}{\|A-B\|_p}
 &&(p>q).
\end{align*}
The suprema run over pairs in the \(S_p\) unit ball of any common
size. Homogeneity removes the ball restriction for \(H_{p,q}\).
Antipodal scalars and differentiation at \(1\), respectively, give
\[
 H_{p,q}\ge 2^{1-p/q},\qquad L_{p,q}\ge p/q .
\]
With our normalization, raising the H\"older bound to the \(q\)-th
power gives the factor \(2^{q-p}\).

Hein\"avaara \cite[Question~3.12]{hei} asked for these two
constants. Ricard \cite{ric,ric2} established continuity estimates
with the indicated exponents for noncommutative \(L_p\) spaces.
Joci\'c \cite[Theorem~3.4]{joc} proved the sharp H\"older bound
when \(q\ge2p\), in a form that implies all the partial sums
below. For \(p=1\) and every \(1<q<2\), Hein\"avaara
\cite[pp.~5--6]{hei} reported counterexamples to the scalar
bound. The following results give ranges of equality and failure
inside \(1<p<q<2p\).

\begin{thm}\label{th:hold}
Suppose \(1\le p<q<\infty\) and
\begin{equation}\label{range}
 q\ge2p\qquad\text{or}\qquad \frac1p+\frac1q\le1.
\end{equation}
Then \(H_{p,q}=2^{1-p/q}\). For every \(k\),
\begin{equation}\label{target}
 \sum_{i=1}^k s_i\big(M_{p,q}(A)-M_{p,q}(B)\big)^q
 \le 2^{q-p}\sum_{i=1}^k s_i(A-B)^p .
\end{equation}
If \(q<2p\) in \eqref{range}, finite matrices give equality in the
full sum exactly when unitary changes of bases in the domain and
range put the pair in the form
\[
 A=A_0\oplus A_1,\qquad B=A_0\oplus(-A_1).
\]
In contrast, \(H_{p,10p/7}>2^{3/10}\) for \(1\le p\le21/20\).
Real symmetric matrices of size two suffice for the strict inequality.
\end{thm}

For example, \eqref{target} holds for every \(q>p\) if \(p\ge2\).
It also holds for \(3/2<p<2\) and \(p/(p-1)\le q<2p\).
We prove this part by a weighted estimate on the diagonal of a
resolvent difference in a basis that diagonalizes the input
difference. The proof retains the signs of the diagonal entries.

\begin{thm}\label{th:lip}
If \(1\le q<p<\infty\) and
\[
 p\ge2q\qquad\text{or}\qquad q\le2\le p ,
\]
then \(L_{p,q}=p/q\).
More precisely, with \(r=p/q\),
\begin{equation}\label{lip2}
 \|P_r(A)-P_r(B)\|_q
 \le r\left(\frac{\|A\|_p^p+\|B\|_p^p}{2}\right)^{(r-1)/p}
       \|A-B\|_p .
\end{equation}
\end{thm}

For \(p\ge2q\) we prove a stronger estimate for \(P_r(A)X-XP_r(B)\) with
self-adjoint \(A,B\) and any \(X\). It pairs consecutive members
of a single ordered list formed from the two spectra.
The threshold \(r=2\) is necessary for that partial-sum estimate.
For \(q\le2\le p\), a separate interpolation argument gives
the norm inequality even below that threshold.

For a projection \(P=P^*=P^2\), put \(Q_PX=X-PXP\) and set
\[
 K_p=\sup_P\|Q_P:S_p\longrightarrow S_p\|,
\]
allowing all finite orders and ranks, including zero. This is the
norm of the Schur multiplier with symbol
\(\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)\)
with arbitrary matrix blocks.

\begin{thm}\label{th:diag}
For \(p<q\) put \(\eta=1-p/q\). Then
\begin{equation}\label{holdall}
 H_{p,q}\le\frac{2^\eta(1+3\eta)}{1-\eta}.
\end{equation}
In particular \(H_{p,q}\to1\) uniformly as \(\eta\downarrow0\).
In the reverse direction,
\begin{equation}\label{jumplim}
 \lim_{h\downarrow0}\ 
 \sup_{\substack{1\le q<p<\infty\\p/q\le1+h}} |L_{p,q}-K_p|=0 .
\end{equation}
Here \(K_2=1\), \(K_p=K_{p/(p-1)}\), and \(K_p>1\) for \(p\ne2\).
We have \(1.037541006105<K_4<1.037541006106\), and
\(K_p\to2/\sqrt3\) at both ends \(p\downarrow1\) and
\(p\to\infty\).
\end{thm}

Thus for each fixed \(p\ne2\), \(1<p<\infty\), the scalar
Lipschitz constant fails throughout an interval just below \(p\).
For \(p=4\), Proposition~\ref{prop:witness} gives the explicit
interval \(40/11\le q<4\). Example~\ref{ex:finite} gives a pair of
positive matrices at \(q=15/4\).
On the other side, \eqref{holdall} and the first range in
\eqref{range} give a common bound \(5\sqrt2\) for all
\(1\le p<q<\infty\) on Schatten classes.

The difference between a general matrix \(X\) and \(X=I\)
matters in these questions. Joci\'c \cite[Theorems~3.1--3.4 and
p.~33]{joc} treated signed powers in inequalities comparing
\(\phi_r(A)X-X\phi_r(B)\) from below with \(AX-XB\).
For positive operators Lazarevi\'c \cite[Theorem~5.1]{laz}
proved a sharp weak majorization for every \(r>1\).
For arbitrary signs, Theorem~\ref{th:quasi} below gives partial
sums with an intervening contraction under the stronger exponent
condition \(1/p+2/q\le1\). The quasicommutator bound yielding
\eqref{lip2} runs in the opposite direction.

Three earlier papers in this series concern related stability estimates.
The Ky Fan bounds of \cite{cgi56} control commutators of nonnegative
operator monotone functions on the positive half-line.
The fractional-power estimates of \cite{cgi89} treat positive matrices,
including sharp asymptotics at small Schatten exponents.
The optimization in \cite{cgi102} chooses an approximating map under
a Lipschitz constraint. Here the map is fixed by polar decomposition,
and the optimal constants measure its distortion between two Schatten balls.

We work first with finite matrices. Section~\ref{sec:infty}
gives the passage to Schatten classes on Hilbert space.

\section{Matrix comparisons}\label{sec:comp}

For \(D\) write \(\ky D=\sum_{i\le k}s_i(D)\). We pad lists by
zeros when needed. We use von Neumann's trace inequality and its
variational consequence
\[
 \ky D=\max_{\rank Z\le k,\ \|Z\|_\infty\le1}
          |\tr Z^*D|.
\]
For decreasing nonnegative lists \(x,y\) write \(x\wmaj y\) if
every prefix sum of \(x\) is bounded by the corresponding sum of
\(y\). Then \(x^a\wmaj y^a\) for \(a\ge1\). Indeed, the sum of
\((x_i-b)_+\) over a prefix is the maximum of
\(\sum_{i\le j}x_i-jb\) over all shorter or equal prefixes,
including the empty one. For \(a>1\) integrate against
\(a(a-1)b^{a-2}\dd b\).

We will pass from self-adjoint to arbitrary matrices by means of
\[
 \wh A=\begin{pmatrix}0&A\\A^*&0\end{pmatrix},\qquad
 \phi_r(\wh A)=\wh{P_r(A)} .
\]
Each nonzero singular value occurs twice in the dilation.
Consequently the estimate at \(2k\) for dilations gives the
estimate at \(k\) for the original matrices. In norm inequalities
the factor \(2^{1/p}\) in the \(S_p\) norm must be retained.

Here are the multiplier facts used in the proofs. If
\(m_{ij}=\scal{\xi_i}{\zeta_j}\) with both families bounded in
Hilbert norm by \(\sqrt c\), then entrywise multiplication
\(D\mapsto m\circ D\) has norm at most \(c\) on every Ky Fan
norm and every Schatten norm. For the operator norm use the
compression of \(D\otimes I\) by the two maps
\(e_i\mapsto e_i\otimes\xi_i\) and
\(e_j\mapsto e_j\otimes\zeta_j\). Duality gives the trace norm
bound. For the Ky Fan norm, test against a rank-\(k\) contraction
and apply the adjoint multiplier to that contraction. Its image
has operator norm at most \(c\) and trace norm at most \(kc\).
The variational formula or the trace inequality gives the claim.
We use rectangular restrictions of positive semidefinite
kernels whose diagonal is at most \(c\).

\begin{lem}\label{lem:sinh}
For \(0<a<b\) the kernel
\[
 h(u-v)=\frac{\sinh(a(u-v))}{\sinh(b(u-v))}
\]
is positive semidefinite on the real line, with diagonal \(a/b\).
The functions \(\ee^{-\gamma|u|}\) for \(\gamma\ge0\) and
\(1-|\tanh u|\) also define positive semidefinite difference
kernels with diagonal one.
\end{lem}
\begin{proof}
Put \(\alpha=a/b\). The divided difference of \(x^\alpha\) at
\(x,y>0\) is a positive multiple of
\[
 \int_0^\infty\frac{t^\alpha}{(t+x)(t+y)}\dd t ,
\]
by scaling the integral for \(x^\alpha\) with integrand
\(t^{\alpha-1}x/(t+x)\). Take \(x=\ee^{2bu},y=\ee^{2bv}\)
and multiply by \((xy)^{(1-\alpha)/2}\). This gives \(h(u-v)\).
For the second assertion each nonconstant function on the
positive half-line is decreasing and convex with limit zero.
It is a positive mixture of \((t-|u|)_+\), by integrating its
second derivative twice. Each such triangle is the autocorrelation
of an interval indicator.
\end{proof}

If \(A,B\) have real eigenvalues \(a_i,b_j\), we often use their
two eigenbases as the left and right coordinates. Then
\[
 f(A)X-Xf(B)=f^{[1]}(a_i,b_j)\circ(AX-XB),\qquad
 f^{[1]}(x,y)=\frac{f(x)-f(y)}{x-y}.
\]
At coincidence we use the derivative if available. For a
quasicommutator the coincident entry of \(AX-XB\) is zero.

\section{A weighted inequality for a signed resolvent}\label{sec:res}

Let \(C,E\) be self-adjoint and choose an orthonormal basis in
which
\[
 D=C-E=\diag(\sigma_i d_i),\qquad
 d_1\ge\cdots\ge d_n\ge0,\qquad \sigma_i\in\{-1,1\}.
\]
The signs at zero are immaterial. For \(\beta>0\) set
\[
 f_\beta(x)=\frac{x}{1+\beta|x|},\qquad
 l_i=\sigma_i\big(f_\beta(C)-f_\beta(E)\big)_{ii}.
\]
The \(l_i\) are signed diagonal entries. They need not be
decreasing.

\begin{lem}\label{lem:res}
For \(a\ge1\) and every \(k\),
\begin{equation}\label{res}
 \sum_{i\le k}d_i^a l_i\le
 \sum_{i\le k}\frac{d_i^{a+1}}{1+\beta d_i/2}.
\end{equation}
At equality each basis vector \(e_i\) with \(i\le k,\ d_i>0\)
satisfies
\begin{equation}\label{rig}
 Ce_i=\tfrac12\sigma_i d_i e_i,\qquad
 Ee_i=-\tfrac12\sigma_i d_i e_i .
\end{equation}
\end{lem}

\begin{proof}
Write \(R_C=(I+\beta|C|)^{-1}\) and put
\[
 L_C(t)=|C|\ee^{-t|C|}R_C,\qquad
 J_C(t)=C\ee^{-t|C|}R_C ,
\]
with the same notation for \(E\). We have
\begin{equation}\label{resid}
 f_\beta(C)-f_\beta(E)
 =R_C D R_E+\beta\int_0^\infty
 \big(L_C(t)D L_E(t)-J_C(t)D J_E(t)\big)\dd t .
\end{equation}
In the two eigenbases the scalar multiplier of \(D\) on the right
at \(x,y\) is
\[
 \frac{1}{(1+\beta|x|)(1+\beta|y|)}
 \left(1+\beta\frac{|xy|-xy}{|x|+|y|}\right),
\]
with zero for the inner quotient at \(x=y=0\).
This is the divided difference of \(f_\beta\), as one sees
separately for equal and opposite signs.

Return to the eigenbasis of \(D\). Define a symmetric nonnegative
matrix
\[
 W_{ij}=\frac12\sum_{S=C,E}
 \left(|(R_S)_{ij}|^2+
 \beta\int_0^\infty
   \big(|(L_S(t))_{ij}|^2+|(J_S(t))_{ij}|^2\big)\dd t\right).
\]
Here and below the sum has two terms even when \(C=E\).
Bounding each product in \eqref{resid} by half the sum of its
squared moduli gives
\begin{equation}\label{rows}
 l_i\le\sum_j W_{ij}d_j,\qquad
 \sum_j W_{ij}=\tfrac12(R_C+R_E)_{ii}
                 \le 1-\tfrac{\beta}{2}l_i .
\end{equation}
The identity follows from
\(R_S^2+\beta\int_0^\infty (L_S(t)^2+J_S(t)^2)\dd t=R_S\).
The last inequality uses \(R_S=I-\beta|f_\beta(S)|\).
It follows that
\begin{equation}\label{diffusion}
 (1+\beta d_i/2)l_i\le d_i+\sum_jW_{ij}(d_j-d_i).
\end{equation}
Multiply by \(w_i=\one_{i\le k}d_i^a/(1+\beta d_i/2)\). These
weights decrease because \(a\ge1\). By symmetry the contribution
from the last sum is
\[
 -\tfrac12\sum_{i,j}W_{ij}(w_i-w_j)(d_i-d_j)\le0 .
\]
This proves \eqref{res}.

If equality holds, then for every positive weight there is equality
in the row sum bound in \eqref{rows}. The spectral measures at
\(e_i\) of \(\sigma_i C\) and \(-\sigma_i E\) must both be
supported in \([0,\infty)\), since the two nonnegative sign
defects have zero expectation. Their two means add to \(d_i\).
By strict concavity of \(u/(1+\beta u)\) on that half-line, the
average of the two probability measures gives
\[
 l_i\le 2 f_\beta(d_i/2).
\]
Each such inequality must be an equality by \eqref{res}.
The averaged measure is then a point mass at \(d_i/2\), proving
\eqref{rig}.
\end{proof}

\begin{prop}\label{prop:weighted}
For \(1<r<2\), \(a\ge1\), and \(T=\phi_r(C)-\phi_r(E)\),
\begin{equation}\label{inverse}
 2^{1-r}\sum_{i\le k} d_i^{a+r}
 \le\sum_{i\le k}d_i^a\sigma_i T_{ii}
 \le\sum_{i\le k} d_i^a s_i(T).
\end{equation}
Equality in the first inequality implies \eqref{rig} on the
positive part of the prefix.
\end{prop}

\begin{proof}
For a positive number \(c_r\) depending only on \(r\),
\[
 \phi_r(x)=c_r\int_0^\infty
       (x-f_\beta(x))\,\beta^{-r}\dd\beta .
\]
Indeed, \(c_r^{-1}=\int_0^\infty u^{1-r}/(1+u)\dd u\).
Subtract \eqref{res} from \(\sum_{i\le k}d_i^{a+1}\) on both
sides and integrate. The scalar comparison term contains
\(2\phi_r(d_i/2)\), giving the first inequality. Equality forces
equality in \eqref{res} for almost every \(\beta\). The second
inequality is the trace inequality with diagonal test matrix
\(\diag(\one_{i\le k}\sigma_i d_i^a)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hold} in the second range with \(q<2p\)]
For self-adjoint \(A,B\) take
\[
 r=q/p,\qquad a=q-r,\qquad C=\phi_{1/r}(A),\quad E=\phi_{1/r}(B).
\]
Then \(1<r<2\), \(a\ge1\), \(p>1\), and
\(a\,p/(p-1)=q\). Since \(T=A-B\), \eqref{inverse} gives
\[
 2^{1-r}\sum_{i\le k}d_i^q
 \le \left(\sum_{i\le k}d_i^q\right)^{1-1/p}
      \left(\sum_{i\le k}s_i(A-B)^p\right)^{1/p}.
\]
This is \eqref{target}, also when the left side is zero.
Dilation proves the rectangular case.

For equality in the full sum, \eqref{rig} makes the support of
\(D\) a reducing subspace on which \(C=-E\). On its orthogonal
complement \(C=E\). Applying \(\phi_r\) preserves these two
relations. For rectangular matrices put \(C_0=P_{1/r}(A)\) and
\(E_0=P_{1/r}(B)\). The support of \(\wh{C_0-E_0}\) is the sum
of the range of \(C_0-E_0\) in the target and the range of
\((C_0-E_0)^*\) in the domain. The reducing decomposition of the
dilations therefore gives exactly the asserted two decompositions
of the original spaces. The converse follows by taking singular
values in the two blocks. The choice \(B=-A\) gives sharpness
for every prefix with positive right side.
\end{proof}

\section{Large inverse powers and a two-dimensional obstruction}
\label{sec:opposite}

\subsection{The range of Joci\'c}
For completeness we give a proof of the part of
Theorem~\ref{th:hold} with \(q\ge2p\), using the comparison of
\cite[Theorem~3.3]{joc}. With \(C,E,D,T\) as above and \(r\ge2\)
we will show
\begin{equation}\label{known}
 2^{1-r}\sum_{i\le k}d_i^r\le\ky T .
\end{equation}
Set \(G=|C|^{r-1}D+D|E|^{r-1}\). In the two eigenbases
\(G-T\) is the Schur product of \(T\) with
\[
 m(x,y)=\frac{x|y|^{r-1}-|x|^{r-1}y}{\phi_r(x)-\phi_r(y)} .
\]
For \(xy\ne0\), put \(u=\frac12\log(|x|/|y|)\). Then
\[
 m(x,y)=
 \frac{\sinh(2u)}{\sinh(2ru)}
 -\sgn x\,\sgn y\,\frac{\sinh((2r-2)u)}{\sinh(2ru)} .
\]
Take continuous values for the hyperbolic quotients at zero,
and set \(m=0\) if \(xy=0\). At coincidence the value chosen
has no effect. Lemma~\ref{lem:sinh} bounds the multiplier norm by
\(1/r+(r-1)/r=1\), so \(\ky G\le2\ky T\).
In the eigenbasis of \(D\), convexity of \(|x|^{r-1}\) gives
\[
 \sigma_i G_{ii}=d_i(|C|^{r-1}+|E|^{r-1})_{ii}
 \ge 2d_i(d_i/2)^{r-1}.
\]
Testing on the signed prefix proves \eqref{known}. Raise the two
lists in this weak majorization to power \(p\) and substitute
\(C=\phi_{1/r}(A), E=\phi_{1/r}(B), r=q/p\). This gives
\eqref{target}, followed as before by dilation.

\subsection{Failure for interior exponents}
For \(1<r=q/p<2\) and \(0<t<1\), put
\[
 C=\begin{pmatrix}1&0\\0&-t\end{pmatrix},\qquad
 V=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 A=\phi_r(C+zV),\quad B=-\phi_r(C-zV)
\]
with \(z\) real. The difference of the images is always \(2C\).
Conjugating by \(\diag(1,-1)\) shows that \((A-B)/2\) is the
diagonal part of \(A\). Its entries are
\begin{align}
 x_1&=1+\frac{r-1+rt-t^r}{(1+t)^2}z^2+O_{r,t}(z^4),\notag\\
 x_2&=-t^r+\frac{1-rt^{r-1}-(r-1)t^r}{(1+t)^2}z^2
          +O_{r,t}(z^4).\label{diagpert}
\end{align}
Indeed the two eigenvalues of \(C+zV\) are
\((1-t\pm\sqrt{(1+t)^2+4z^2})/2\). The weight of the negative
eigenvalue on the first coordinate is
\((1-(1+t)/\sqrt{(1+t)^2+4z^2})/2\).
Expanding these expressions gives \eqref{diagpert}. Thus
\begin{align}
 2^{-p}\|A-B\|_p^p&=1+t^q+\frac{pz^2}{(1+t)^2}F+O_{p,r,t}(z^4),
 \label{pert}\\
 F&=r-1+rt-t^r-t^{q-r}\big(1-rt^{r-1}-(r-1)t^r\big).\notag
\end{align}
The scalar bound would require the left side of \eqref{pert}
to be at least \(1+t^q\). For \(p=1\), letting \(t\downarrow0\)
gives \(F\to r-2<0\). For an explicit interval take
\(r=10/7\) and \(t=2^{-14}\). If \(1\le p\le21/20\), then
\(t^{q-r}\ge1/2\), \(t^{r-1}=1/64\), \(t^r=2^{-20}\). Hence
\[
 F\le \frac37+\frac{10}{7\cdot 2^{14}}-2^{-20}
       -\frac12\left(1-\frac{10}{7\cdot64}-\frac37\,2^{-20}\right)
 <0.
\]
For all sufficiently small nonzero \(z\) the claimed violation
follows. A common rescaling places both inputs in the unit ball.
For instance at \(p=21/20,\ q=3/2,\ z=10^{-5}\) the deficit
\(1+t^q-|x_1|^p-|x_2|^p\) is between \(6.3181\cdot10^{-12}\)
and \(6.3182\cdot10^{-12}\), by rational bisection in the exact
two-eigenvalue formula above.
This completes the proof of Theorem~\ref{th:hold}.

\subsection{Signed powers with an intervening contraction}
The argument of Section~\ref{sec:res} has a version for
\(AX-XB\) with a different kernel and a different weight.
It gives the following part of the signed-power comparison.

\begin{thm}\label{th:quasi}
Let \(A,B\) be self-adjoint and \(X\) a contraction between their
spaces. For \(1\le p<q<\infty\), suppose
\begin{equation}\label{qrX}
 q\ge3p\qquad\text{or}\qquad 1/p+2/q\le1.
\end{equation}
Then for all \(k\),
\begin{equation}\label{ineqX}
 \sum_{i\le k}s_i(\phi_{p/q}(A)X-X\phi_{p/q}(B))^q
 \le2^{q-p}\sum_{i\le k}s_i(AX-XB)^p .
\end{equation}
For \(k=1\) this holds for all \(p<q\).
\end{thm}

The range \(q\ge3p\) follows from
\cite[Theorem~3.2]{joc} by replacing \(B\) by \(-B\) and
taking the \(p\)-th powers in a weak majorization.
The two ranges have different proofs. Sharpness follows from
\(X=I,\ B=-A\).

\begin{proof}
For a self-adjoint \(C\) and a self-adjoint contraction \(K\),
take a basis where \(D=\mathrm i[C,K]=\diag(\sigma_i d_i)\)
as in Section~\ref{sec:res}. Let \(r=q/p\).
We first record the argument for \(r\ge3\). The multiplier
comparison in \eqref{known}, applied in the eigenbasis of \(C\)
to \(\mathrm i[\phi_r(C),K]\), gives
\[
 \ky{|C|^{r-1}D+D|C|^{r-1}}\le2\ky{\mathrm i[\phi_r(C),K]} .
\]
Indeed the same identity holds with \(D=\mathrm i[C,K]\) since
the two commutators contain the same matrix entries of \(\mathrm iK\)
as factors in this basis. In the eigenbasis of \(D\), we have
\(d_i\le2\|Ce_i\|\), so
\[
 (|C|^{r-1})_{ii}\ge\|Ce_i\|^{r-1}\ge(d_i/2)^{r-1}
\]
by convexity of the power \((r-1)/2\). Testing with the signed
prefix gives
\(2^{1-r}\sum_{i\le k}d_i^r\le\ky{\mathrm i[\phi_r(C),K]}\).
Take the \(p\)-th powers of these lists and use the block
substitution at the end of the proof.

Now let \(1<r<3\). For \(\beta>0\) put
\[
 \rho(x)=(1+\beta^2 x^2)^{-1/2},\qquad
 f(x)=x\rho(x),\qquad z(x)=\frac{\beta x}{1+\sqrt{1+\beta^2 x^2}}.
\]
The substitution \(\theta=\arctan(\beta x)\) gives
\(\rho(x)=\cos\theta,\ \beta f(x)=\sin\theta,\ z(x)=\tan(\theta/2)\).
Consequently
\[
 f^{[1]}(x,y)=\rho(x)\rho(y)\frac{1-z(x)z(y)}{1+z(x)z(y)}
 =\rho(x)\rho(y)\left(1+2\sum_{j\ge1}(-z(x)z(y))^j\right).
\]
For \(R_j=\rho(C)z(C)^j\) we have
\(\mathrm i[f(C),K]=R_0DR_0+2\sum_{j\ge1}(-1)^j R_jDR_j\).
All sums converge in finite dimensions since \(\|z(C)\|_\infty<1\).
The symmetric nonnegative matrix
\[
 W_{il}=|(R_0)_{il}|^2+2\sum_{j\ge1}|(R_j)_{il}|^2
\]
has row sums \(\mu_i=\rho(C)_{ii}\), since
\(\rho^2(1+z^2)/(1-z^2)=\rho\).
For \(l_i=\sigma_i(\mathrm i[f(C),K])_{ii}\) this gives
\[
 l_i\le d_i\mu_i+\sum_l W_{il}(d_l-d_i).
\]
There is also an independent estimate from the contraction,
\[
 l_i\le 2\|f(C)e_i\|\le (2/\beta)\sqrt{1-\mu_i^2},
\]
using \(\beta^2 f^2=1-\rho^2\) and
\((\rho(C)^2)_{ii}\ge\mu_i^2\).

For \(d_i>0\), the tangent to the last scalar bound at
\(c_i=(1+\beta^2d_i^2/4)^{-1/2}\) has value \(d_ic_i\) and
slope \(-4/(\beta^2d_i)\). Take the weighted average of the
first estimate and this tangent bound with weights
\(c_i^2\) and \(1-c_i^2\). The coefficients of \(\mu_i-c_i\)
cancel, leaving
\[
 l_i\le d_i c_i+c_i^2\sum_l W_{il}(d_l-d_i).
\]
At zero use the first estimate directly. For \(a\ge2\) the
weights \(\one_{i\le k}d_i^a c_i^2\) decrease in \(i\).
The symmetry argument in Lemma~\ref{lem:res} yields
\(\sum_{i\le k}d_i^a l_i\le\sum_{i\le k}d_i^{a+1}c_i\).
For \(k=1\) the drift is already nonpositive.

The integral of \(x-f(x)\) against
\(\beta^{-r}\dd\beta\) is a positive multiple of \(\phi_r(x)\).
The integrand before weighting is \(O_x(\beta^2)\) at zero
and bounded at infinity. This gives convergence precisely for
\(1<r<3\) when \(x\ne0\). Subtracting and integrating as in
Proposition~\ref{prop:weighted}, we obtain
\[
 2^{1-r}\sum_{i\le k}d_i^{a+r}
 \le \sum_{i\le k}d_i^a s_i(\mathrm i[\phi_r(C),K]).
\]
The first singular value alone satisfies
\(2^{1-r}d_1^r\le\|\mathrm i[\phi_r(C),K]\|_\infty\).
For the general prefix take \(a=q-r\ge2\) by \eqref{qrX}
in the range under consideration. Apply H\"older's inequality
as in Section~\ref{sec:res}, with
\(C=\phi_{1/r}(A)\oplus\phi_{1/r}(B)\) and \(K=\wh X\).
Counting both copies of the singular values proves \eqref{ineqX}.
\end{proof}

For example, the theorem applies at \(p=2,\ 4\le q<6\).
At \(p=1\) it leaves the partial sums with \(k>1\) and
\(2\le q<3\) outside its range.

\begin{ex}\label{ex:jensen}
The diagonal comparison in the proof for \(r\ge3\) can fail at
\(r=2\), even for a unitary \(K\). Set
\[
 E=-\frac7{24}\begin{pmatrix}1&1\\1&1\end{pmatrix},
 \quad F=E+\diag(1,-1),\quad C=F\oplus E,\quad K=\wh{I_2}.
\]
The unit vector \(w=(3\mathrm i,\mathrm i,3,-1)^{\mathsf T}/\sqrt{20}\)
satisfies \(\mathrm i[C,K]w=w\). Direct squaring gives
\(|F|=12(F^2+I)/25\), and \(|E|=-E\). Thus
\(\scal w{|C|w}=59/120<1/2\). The failure concerns this choice
of eigenvector in the diagonal proof. The original difference
inequality at \(r=2\) holds by \eqref{known}.
\end{ex}

\section{Pairing the two spectra}\label{sec:pair}

\begin{thm}\label{th:pair}
Let \(A=A^*\), \(B=B^*\) have orders \(m,n\), let \(X\) be
\(m\)-by-\(n\), and let \(r\ge2\). Arrange the eigenvalues of
\(|A|^{r-1}\oplus|B|^{r-1}\) in decreasing order
\(c_1,\ldots,c_{m+n}\), and set
\(\omega_i=(c_{2i-1}+c_{2i})/2\) for \(i\le\min(m,n)\).
Then
\begin{equation}\label{pair}
 \ky{\phi_r(A)X-X\phi_r(B)}
 \le r\sum_{i=1}^k\omega_i s_i(AX-XB)
 \qquad (1\le k\le\min(m,n)).
\end{equation}
\end{thm}

\begin{proof}
Write \(D=AX-XB\). We bound the multiplier with symbol
\(\phi_r^{[1]}(x,y)\) in the two eigenbases. For \(h>0\) put
\(x_h=\sgn(x)\min(|x|,h)\). For the variable \(u=h^{r-1}\)
write
\[
 m_u(x,y)=\frac{\mathrm d}{\mathrm d u}\phi_r^{[1]}(x_h,y_h).
\]
The divided difference starts at zero at \(u=0\), is continuous
and piecewise continuously differentiable, and is constant
after both points have been reached. Thus its final value is
\(\int_0^\infty m_u(x,y)\dd u\).

Call a point high if its modulus exceeds \(h\), and low otherwise.
We can omit the finitely many threshold values. On two low points
\(m_u=0\). On two high points its value is \(r\) for equal signs
and \(1\) for opposite signs. If \(x\) is high and \(y\) low,
write \(z=y/x_h\). Differentiation gives
\begin{equation}\label{mixed}
 m_u(x,y)=g(z)=
 \frac{r-1-rz+\phi_r(z)}{(r-1)(1-z)^2},\qquad -1<z<1 .
\end{equation}
For \(z\ge0\) the numerator is the Taylor remainder of \(z^r\)
at one. Its second derivative on \([0,1]\) lies between zero and
\(r(r-1)\). For \(z=-t<0\) the numerator is
\(r-1+rt-t^r\), between zero and \((r-1)(1+t)^2\) because
\(r\le2(r-1)\). Hence \(0\le g\le r/2\).

\smallskip
\noindent\textit{Operator norm of one layer.}
Combine the two spectra. Assign the two high signs vectors with
Gram matrix
\[
 G=\begin{pmatrix}r&1\\1&r\end{pmatrix}.
\]
For each low point \(y\), choose the vector in the high span with
inner products \(v=(g(y/h),g(-y/h))^{\mathsf T}\).
Its squared norm \(v^{\mathsf T}G^{-1}v\) is convex on
\([0,r/2]^2\) and takes the following corner values
\[
 0,\qquad \frac{r^3}{4(r^2-1)},\qquad
 \frac{r^3}{4(r^2-1)},\qquad \frac{r^2}{2(r+1)},
\]
all at most \(r/2\). Let \(\xi_x\) be the assigned vector and
\(\zeta_x=\xi_x\) on low points, zero on high points.
The kernel \(m_u\) is the difference of their two Gram matrices.
In the factorization using \(\xi_x\oplus\zeta_x\) on the left
and \(\xi_y\oplus(-\zeta_y)\) on the right, squared norms are
bounded by \(r\). Section~\ref{sec:comp} bounds the multiplier
on each Ky Fan norm by \(r\).

\smallskip
\noindent\textit{Number of high points.}
Let \(n_A,n_B\) count the high points on the two sides. For
contractions \(Y,Z\),
\[
 |\tr Z^*(m_u\circ Y)|
 \le \frac r2\sum_{i,j}
  \big(\one_{|a_i|>h}+\one_{|b_j|>h}\big)|Z_{ij}|\,|Y_{ij}|
 \le \frac r2(n_A+n_B).
\]
The last bound uses Cauchy--Schwarz on each selected row and
column. For \(Y,Z\) of ranks at most \(j,k\), respectively, the
two estimates together give
\[
 |\tr Z^*(m_u\circ Y)|\le r\min\{j,k,(n_A+n_B)/2\}.
\]
The count \(n_A+n_B\) is exactly \(\#\{i:c_i>u\}\). Consequently
\[
 \int_0^\infty\min\{j,k,(n_A+n_B)/2\}\dd u
  =\tfrac12\sum_{i\le2\min(j,k)}c_i
  =\sum_{i\le\min(j,k)}\omega_i .
\]
This identity includes layers with an odd number of high points.

Finally use the singular value decomposition
\(D=\sum_{j=1}^{\min(m,n)}(s_j(D)-s_{j+1}(D))Y_j\)
with \(Y_j\) partial isometries of rank \(j\) and a terminal zero.
Integrate the last test bound for each \(Y_j\) and sum by parts.
Taking the supremum over \(Z\) yields \eqref{pair}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lip} for \(p\ge2q\)]
The list \(\omega_i s_i(D)\) is decreasing. By
Theorem~\ref{th:pair}, weak majorization followed by H\"older's
inequality with \(1/q=1/p+(r-1)/p\) gives
\begin{align}
 \|\phi_r(A)X-X\phi_r(B)\|_q
 &\le r\|\omega\|_{p/(r-1)}\|AX-XB\|_p \notag\\
 &\le r\left(\frac{\|A\|_p^p+\|B\|_p^p}{2}\right)^{(r-1)/p}
       \|AX-XB\|_p .\label{qlip}
\end{align}
The second inequality follows from convexity on each pair.
Set \(X=I\) for the self-adjoint dilations of the original pair.
The two powers of two on the right multiply to \(2^{r/p}=2^{1/q}\),
which cancels the dilation factor on the left. This proves
\eqref{lip2}. The scalar lower bound gives the constant.
\end{proof}

For \(1<r<2\), take \(A=B=\diag(1,0)\) and \(X\) the matrix
exchanging the axes. At \(k=2\) the two sides of \eqref{pair}
are \(2\) and \(r\). This example concerns the paired partial
sums. It does not determine the exact Lipschitz constant in that
range.

\subsection{The range crossing two}\label{sec:cross}

There is another route to \eqref{qlip}. It reaches the whole
range \(q\le2\le p\) using only an entrywise bound.

\begin{lem}\label{lem:weight}
Let \(1\le q<p<\infty,\ q\le2\le p\), and let
\(\delta=1/q-1/p\). Take \(u_i,v_j\ge0\) and put
\[
 w_{ij}=(u_i+v_j)/2,\qquad W=(\sum_i u_i+\sum_j v_j)/2 .
\]
For every complex symbol satisfying \(|m_{ij}|\le w_{ij}^\delta\),
\begin{equation}\label{arb}
 \|m\circ Y\|_q\le W^\delta\|Y\|_p .
\end{equation}
\end{lem}
\begin{proof}
For \(0\le a\le1,\ h=2/(1-a)\), we claim
\begin{equation}\label{w2}
 \sum_{ij} w_{ij}^a |Y_{ij}|^2\le W^a\|Y\|_h^2,
\end{equation}
with zeroth powers equal to one. At zero this is an identity.
At one, every row and every column has Euclidean norm at most
\(\|Y\|_\infty\). For \(0<a<1\), assume \(W>0\) and take
\(Y=U|Y|\) with \(\|Y\|_h=1\). On the strip \(0\le\Re z\le1\)
consider the matrix with entries
\[
 w_{ij}^{z/2}\big(U|Y|^{h(1-z)/2}\big)_{ij}.
\]
Use zero at zero weights and on the kernel in the spectral power.
Its Hilbert--Schmidt norm on the two boundary lines is bounded by
one and \(\sqrt W\), respectively, by the endpoint estimates.
Testing against each fixed Hilbert--Schmidt unit vector and using
the three-lines lemma gives \eqref{w2} at \(z=a\).
Now put \(a=1-2/p\) and \(b=1-2/q'\), where \(q'=\infty\)
at \(q=1\). Both are nonnegative and \(a+b=2\delta\).
Apply Cauchy--Schwarz to
\(\sum_{ij}w_{ij}^{a/2}|Y_{ij}|w_{ij}^{b/2}|Z_{ij}|\)
and use \eqref{w2} on each factor. Duality proves \eqref{arb}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:lip}]
Let \(x_i,y_j\) be the two spectra, \(u_i=|x_i|^p\),
\(v_j=|y_j|^p\). Since \(0<r-1<p\), the power mean inequality
and convexity give
\[
 \frac{\phi_r^{[1]}(x_i,y_j)}r
 =\int_0^1|\tau x_i+(1-\tau)y_j|^{r-1}\dd\tau
 \le \left(\frac{|x_i|^p+|y_j|^p}{2}\right)^{(r-1)/p}.
\]
The inequality is strict when \(x_i\ne y_j\).
Lemma~\ref{lem:weight} with \(Y=AX-XB\) gives \eqref{qlip},
strict in finite dimensions for \(Y\ne0\) since the support of
\(Y\) avoids equal spectral points. Dilation and the scalar lower
bound finish the proof.
\end{proof}

The crossing condition in Lemma~\ref{lem:weight} is necessary
for arbitrary symbols. With all weights one, let the symbol be
a sign matrix \(R\) of order \(n=2^j\) with \(R^*R=nI\),
obtained by tensor powers of
\(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\).
For \(q>2\) take \(Y=R\). The ratio of the two sides of
\eqref{arb} is \(n^{1/2-1/q}\). For \(p<2\) take \(Y\) all ones.
The ratio is \(n^{1/p-1/2}\). This explains the restriction on
a proof using entrywise domination alone.

\section{Divided differences on either side of one}\label{sec:dd}

\subsection{Exponents below one}
Let \(0<\eta<1\) and \(\theta=1-\eta\). For real nonzero \(x,y\)
put \(v=\tfrac12\log(|x|/|y|)\). Direct division gives
\[
 \phi_\theta^{[1]}(x,y)=
       \max(|x|,|y|)^{-\eta}\big(1+e_\eta(x,y)\big),
 \qquad b_\eta(v)=\ee^{-(1-\eta)|v|}
              \frac{\sinh(\eta v)}{\sinh v},
\]
where \(e_\eta=-b_\eta(v)\) for equal signs and
\(e_\eta=b_\eta(v)|\tanh v|\) for opposite signs. Take
\(e_\eta=0\) if either point is zero, omitting the pair \((0,0)\)
in the divided difference. By Lemma~\ref{lem:sinh} the multiplier
with kernel \(b_\eta\) has norm at most \(\eta\).
Multiplication by \(|\tanh v|\) has norm at most two by the same
lemma. Restriction to equal signs or to opposite signs is
contractive, by averaging the identity with plus or minus left
and right multiplication by the two sign matrices. Zero rows
and columns can first be removed. It follows that the multiplier
with kernel \(e_\eta\) has norm at most \(3\eta\) on every Ky Fan
norm.

Take \(D=AX-XB\) for self-adjoint \(A,B\) and a contraction \(X\).
Write \(E_t=\one_{[0,t]}(|A|),\ F_t=\one_{[0,t]}(|B|)\).
The factor involving the maximum acts on \(D\) by
\[
 D\longmapsto\int_0^\infty\eta t^{-1-\eta} E_t D F_t\dd t .
\]
The joint zero block of \(D\) vanishes. The compression has
\(s_i(E_tDF_t)\le s_i(D)\), and its operator norm is at most
\(2t\). Thus
\begin{align}
 \ky{\phi_\theta(A)X-X\phi_\theta(B)}
 &\le (1+3\eta)\sum_{i\le k}\int_0^\infty
       \eta t^{-1-\eta}\min(s_i(D),2t)\dd t\notag\\
 &=\frac{(1+3\eta)2^\eta}{1-\eta}
            \sum_{i\le k}s_i(D)^{1-\eta} .\label{rough}
\end{align}
Taking \(X=I\) on dilations and raising the weak majorization to
the \(q\)-th power for \(p=q(1-\eta)\) proves \eqref{holdall}.
Together with the scalar bound this proves the uniform limit in
Theorem~\ref{th:diag}.

\subsection{Exponents above one}
Let \(1<p<\infty,\ 0<\eps<\min(1,p-1)\) and set
\[
 r=1+\eps,\qquad q=p/(1+\eps),\qquad s=p/\eps .
\]
In particular \(1/q=1/p+1/s\). For \(xy\ne0\) the corresponding
identity is
\begin{align}
 \phi_r^{[1]}(x,y)
 &=\max(|x|,|y|)^\eps+|xy|^{\eps/2}b_\eps^+(x,y),\label{split}\\
 b_\eps^+(x,y)&=
 \big(\ee^{-2|v|}+\sgn x\,\sgn y\big)
      \frac{\sinh(\eps v)}{\sinh(2v)}.\notag
\end{align}
When one point is zero the second term is zero, including at
\((0,0)\). For example, if \(|x|\ge|y|\) and the signs agree,
subtracting \(|x|^\eps\) and dividing by \(|xy|^{\eps/2}\) gives
\(\ee^{-v}\sinh(\eps v)/\sinh v\). For opposite signs it gives
\(-\ee^{-v}\sinh(\eps v)/\cosh v\). These are the two values in
\eqref{split}. The kernel \(b_\eps^+\), extended by zero on zero
rows and columns, is positive semidefinite with diagonal at most
\(\eps\), by Lemma~\ref{lem:sinh}.

For a nonnegative list \(t=(t_i)\), write
\[
 (\mathcal M_t Y)_{ij}=\max(t_i,t_j)Y_{ij},\qquad
 B_p(s)=\sup_{\|t\|_{\ell_s}\le1}
         \|\mathcal M_t:S_p\longrightarrow S_q\| ,
\]
with the supremum over all finite lists. At a self-adjoint
matrix \(A=\diag(a_i)\), the derivative of \(\phi_r\) in a
self-adjoint direction \(Y\) is
\(\phi_r^{[1]}(a_i,a_j)\circ Y\). To see this in finite
dimensions, approximate \(\phi_r\) and its derivative uniformly
on a compact interval by polynomials and their derivatives.
The formula holds for polynomials. The divided differences
converge uniformly by the mean value theorem, giving uniform
convergence of the derivatives in Hilbert--Schmidt norm.
This proves the formula also at repeated eigenvalues and at zero.

If \(\|A\|_p\le1\), the first term of \eqref{split} acts by
\(\mathcal M_t\) for \(t_i=|a_i|^\eps\), with
\(\|t\|_{\ell_s}\le1\). The remaining term maps \(Y\) to
\[
 |A|^{\eps/2}\big(b_\eps^+\circ Y\big)|A|^{\eps/2}.
\]
Its \(S_q\) norm is at most \(\eps\|Y\|_p\) by
\(\||A|^{\eps/2}\|_{2s}\le1\) and Schatten H\"older.
Integrating along the segment between two self-adjoint inputs
and applying the result to
\(2^{-1/p}\wh A,2^{-1/p}\wh B\) for arbitrary inputs gives
\begin{equation}\label{detol}
 L_{p,q}\le B_p(s)+\eps .
\end{equation}
There is no dimension factor because \(r/p=1/q\).

\section{A uniform estimate for the maximum multiplier}\label{sec:max}

Each level set of the multiplier in \eqref{detol} deletes one
corner. Integrating only its \(S_p\) norm would lose control of
the target \(S_q\) norm in large dimensions. We group the singular
values of the input and of a dual test by their indices.
Averaging the starting point of the groups controls interactions
across their boundaries.

\begin{prop}\label{prop:max}
For fixed \(1<p<\infty\), \(1/q=1/p+1/s\), as \(s\to\infty\),
\[
 \liminf_{s\to\infty}B_p(s)\ge K_p,\qquad B_p(s)\le K_p+O_p(s^{-1/2}) .
\]
\end{prop}
\begin{proof}
We first prove the upper bound, taking \(s\) sufficiently large
in terms of \(p\). Put \(q'=q/(q-1), p'=p/(p-1)\), so
\[
 1/p+1/q'+1/s=1 .
\]
Throughout the proof \(\|t\|_{\ell_s}\le1\). Write \(t_j^*\)
for the decreasing rearrangement, padded by zeros, and let
\(f(v)=t^*_{\lceil v\rceil}\) on \(v>0\). For
\(P_\lambda=\diag(\one_{t_i\le\lambda})\) and
\(N(\lambda)=\#\{i:t_i>\lambda\}\),
\begin{equation}\label{levels}
 \mathcal M_t Y=\int_0^\infty Q_{P_\lambda}Y\dd\lambda,\qquad
 \rank Q_{P_\lambda}Y\le2\min(N(\lambda),\rank Y).
\end{equation}
Indeed \(Q_PY=(I-P)Y+PY(I-P)\).
Also \(\|Q_PY\|_\infty\le2\|Y\|_\infty\).
We use the averages
\[
 H_\gamma f(v)=v^{-\gamma}\int_0^v f(u)\dd(u^\gamma).
\]
They are decreasing. Writing the integral over \(0<u/v<1\)
and using Minkowski's inequality gives
\begin{equation}\label{hardy}
 \|H_\gamma f\|_{L_s(0,\infty)}
 \le\frac{\gamma}{\gamma-1/s}\|f\|_{L_s(0,\infty)}
 \quad(\gamma>1/s).
\end{equation}
For decreasing nonnegative \(g\) we will also use
\begin{equation}\label{dyad}
 \sum_{j\ge0}2^j g(2^j)^s\le 2\int_0^\infty g(u)^s\dd u ,
\end{equation}
by integrating on each preceding half-interval.

\smallskip
\noindent\textit{Separated index blocks.}
Take \(\|Y\|_p,\|Z\|_{q'}\le1\) and split their singular value
decompositions into blocks \(Y_i,Z_i\) of indices
\(2^{i-1}<j\le2^i\) for \(i\ge1\), and the first index for \(i=0\).
Use zero singular values beyond the dimension. Then
\[
 \|Y_i\|_\infty\le 2^{-i/p}y_i,\quad
 \|Z_j\|_\infty\le 2^{-j/q'}z_j,\qquad
 \|y\|_{\ell_p},\ \|z\|_{\ell_{q'}}\le5 .
\]
For instance take \(y_0=\|Y_0\|_p\) and
\(y_i=4^{1/p}\|Y_{i-1}\|_p\) for \(i\ge1\), using monotonicity.
Writing \(m=\min(i,j)\) and \(c_m=2^{m/s}H_1 f(2^m)\),
\begin{equation}\label{bilin}
 |\tr Z_j^*\mathcal M_t Y_i|
 \le4 y_i z_j c_m\,2^{-(i-m)/p-(j-m)/q'} .
\end{equation}
In fact the rank used in the trace pairing at level \(\lambda\)
is at most \(2\min(2^m,N(\lambda))\), and the integral of
\(\min(2^m,N(\lambda))\) is \(\int_0^{2^m} f\).
This proves \eqref{bilin}. By \eqref{hardy} and \eqref{dyad},
\(\|c\|_{\ell_s}\le2^{1/s}s/(s-1)\).
For any fixed \(i-j\), H\"older's inequality for the three
sequences in \eqref{bilin} bounds the sum of the absolute values
by \(C_p 2^{-\delta_p|i-j|}\), with \(\delta_p>0\) independent
of large \(s\) since \(q'\to p'\).

Choose an integer \(L\ge1\) and group consecutive blocks in
sets of length \(L\). Choose the first end index uniformly in
\(\{0,\ldots,L-1\}\), with later end indices spaced by \(L\).
The probability that indices \(i,j\) are separated is at most
\(|i-j|/L\). The mean sum of the absolute values of all
separated pairings is therefore at most \(C_p/L\).

\smallskip
\noindent\textit{Pairings in the same group.}
For any fixed offset write \(U_m,V_m\) for the sums of \(Y_i,Z_i\)
in the group ending at \(m\). The two sequences of norms
\(\|U_m\|_p,\|V_m\|_{q'}\) have respective \(\ell_p,\ell_{q'}\)
norms at most one. Put \(b=(m-2L)_+\) and \(\tau_m=f(2^b)\).
For \(0\le\lambda\le\tau_m\) use the norm \(K_p\) in
\eqref{levels}. Since \(\rank V_m\le2^m\),
\(\|V_m\|_{p'}\le 2^{m/s}\|V_m\|_{q'}\). The contribution in
absolute value from these levels is at most
\begin{equation}\label{low}
 K_p\, 2^{m/s}\tau_m\|U_m\|_p\|V_m\|_{q'} .
\end{equation}
The sum of \(2^m\tau_m^s\) over the end indices is bounded by
\(5\cdot2^{2L}\). Indeed at most three indices lie at or below
\(2L\), and the rest are bounded by \eqref{dyad} with \(g=f\).

The higher levels contribute only when \(m>2L\).
By \eqref{levels},
\begin{align*}
 \int_{\tau_m}^\infty\|Q_{P_\lambda}U_m\|_p\dd\lambda
 &\le 2^{1+1/p}\|U_m\|_\infty
       \int_{\tau_m}^\infty N(\lambda)^{1/p}\dd\lambda\\
 &\le 2^{1+1/p}\|U_m\|_\infty
       \int_0^{2^b} f(u)\dd(u^{1/p}).
\end{align*}
The second inequality follows by integrating the indicators of
\(u\le N(\lambda)\) and using \(N(\lambda)\le2^b\) above the
cutoff. The preceding group contains at least \(2^{m-L-1}\)
singular-value indices. Consequently
\(\|U_m\|_\infty\le2^{(1+L-m)/p}\|U_{m-L}\|_p\).
Pairing with \(V_m\), the higher levels contribute at most
\begin{equation}\label{high}
 C_p 2^{-L/p}\, 2^{m/s}H_{1/p}f(2^{m-2L})
                 \|U_{m-L}\|_p\|V_m\|_{q'} .
\end{equation}
The \(\ell_s\) norm of the coefficients
\(2^{m/s}H_{1/p}f(2^{m-2L})\) here is at most
\(2^{(2L+1)/s}(1-p/s)^{-1}\) by \eqref{hardy}--\eqref{dyad}.

Sum \eqref{low} and \eqref{high} by H\"older's inequality and
average the separated pairings over the offsets. This proves
\[
 |\tr Z^*\mathcal M_t Y|
 \le K_p(5\cdot2^{2L})^{1/s}
   +C_p\left(\frac{2^{-L/p}2^{(2L+1)/s}}{1-p/s}
                      +\frac1L\right).
\]
Taking \(L=\lceil\sqrt s\rceil\) proves the upper bound.
For a fixed finite diagonal projection \(P\ne I\), take \(t_i\)
equal to \(\rank(I-P)^{-1/s}\) on its complement and zero on
its range. Then \(\mathcal M_t=\rank(I-P)^{-1/s} Q_P\).
Let \(s\to\infty\) in this fixed size, then take the supremum
over \(P\), using unitary invariance. This proves the limiting
lower bound.
\end{proof}

\section{The limiting corner}\label{sec:corner}

\subsection{The lower bound and strictness}
By \eqref{detol} and Proposition~\ref{prop:max},
\(\limsup_{q\uparrow p} L_{p,q}\le K_p\). For the reverse bound fix
\(P\) in finite dimension and choose \(c>0\) with
\(A=c(I-P)\) in the interior of the \(S_p\) unit ball.
At \(A\) the derivative of \(\phi_{1+\eps}\) is
\[
 Y\longmapsto c^\eps\big(Q_PY+\eps(I-P)Y(I-P)\big)
\]
on self-adjoint directions. For any direction \(Y\), apply
this calculation to \(\wh Y\) and the projection \(P\oplus P\),
choosing \(c\) in the doubled size. Taking first the directional
derivative and then \(\eps\downarrow0\), the two dilation factors
converge to the same number. We obtain
\[
 \liminf_{q\uparrow p} L_{p,q}\ge\|Q_PY\|_p/\|Y\|_p
 \quad(Y\ne0).
\]
This proves the limit at fixed \(p\).

Clearly \(1\le K_p\le2\). The map \(Q_P\) is an orthogonal
projection for the Hilbert--Schmidt inner product, giving
\(K_2=1\) and \(K_p=K_{p'}\) by duality. Take
\[
 H=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 P=\diag(0,1),\qquad \lambda=(1+\sqrt5)/2.
\]
The eigenvalues of \(H\) are \(\lambda,-1/\lambda\). Hence
\[
 \left.\frac{\dd}{\dd u}\|H+uP\|_p^p\right|_{u=0}
   =p\,\phi_{p-1}(H)_{22}
   =p\,\frac{\lambda^{p-1}-\lambda^{3-p}}{1+\lambda^2}.
\]
For \(p\ne2\) one sign of \(u\) decreases the norm, while
\(Q_P(H+uP)=H\). This proves strictness.

\subsection{Uniformity up to the ends of the exponent scale}
Extend the definition of \(K_p\) to \(p=1,\infty\).
The familiar triangular truncation of order two
\cite{liv} gives
\begin{equation}\label{edges}
 K_1=K_\infty=2/\sqrt3 .
\end{equation}
For a direct verification put \(c=2/\sqrt3\). Use two row
vectors with Gram matrix
\(c\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)\).
The column vectors in their span with inner products
\((1,1)\) and \((1,0)\) both have squared norm \(4/(3c)=c\).
Repeating these vectors gives the upper bound in every block
size. Deleting the last entry of the orthogonal matrix
\[
 \frac1{\sqrt3}\begin{pmatrix}1&\sqrt2\\ \sqrt2&-1\end{pmatrix}
\]
gives operator norm \(c\). Duality gives the other endpoint.

We recall the elementary interpolation fact used below.
For a fixed linear map between matrix spaces the norm from
\(S_a\) to \(S_b\) is log convex along line segments in
\((1/a,1/b)\). To see this, test the trace pairing at an interior
point of the segment with unit matrices in \(S_a,S_{b'}\).
In each polar decomposition replace the modulus \(D\) by
\(D^{a((1-z)/a_0+z/a_1)}\) for the input, and use \(b'\) and
the dual endpoint exponents for the test. Use the adjoint
test at \(\bar z\) to keep the pairing analytic. Keep zero
singular values zero and keep a factor fixed if both its
endpoint exponents are infinite. The boundary norms are at
most one, so the three-lines lemma gives the assertion.
Consequently \(K_p\) is log convex in \(1/p\). It is continuous
on the closed interval in this variable, since it is also lower
semicontinuous as the supremum of fixed finite tests, and bounded
above by its common endpoint value.

For \(s>1\) and \(s'\le p\le\infty\) keep \(1/q=1/p+1/s\) in
the definition of \(B_p(s)\). By \eqref{levels}, on an operator
norm contraction the sum of the first \(k\) singular values of
\(\mathcal M_t Y\) is at most
\[
 K_\infty\int_0^\infty\min\{k,2N(\lambda)\}\dd\lambda
   =K_\infty\sum_{i\le k}t^*_{\lceil i/2\rceil}.
\]
Taking the \(s\)-th powers, then using duality, yields
\[
 B_\infty(s)=B_{s'}(s)\le 2^{1/s}K_\infty .
\]
Interpolation gives this bound throughout the interval.

Suppose \(p_j>q_j\ge1\), \(p_j/q_j\to1\), and \(1/p_j\to1/p_0\),
allowing \(p_0=1,\infty\). Here \(s_j=p_j/(p_j/q_j-1)\to\infty\).
For an interior limit \(p_0\), interpolate at fixed \(s_j\)
between \(p_0\) and the endpoint \(s_j'\) or \(\infty\) on the
side of \(p_j\). The interpolation weight of that endpoint tends
to zero. Proposition~\ref{prop:max} gives
\(\limsup_j B_{p_j}(s_j)\le K_{p_0}\).
At the ends the same conclusion follows directly from
\eqref{edges}. The derivative estimate \eqref{detol} remains
valid at \(q=1\) by the same proof, so this bounds the upper
limit of the Lipschitz constants. For the lower limit use the
fixed finite derivative tests above, with \(c\) small enough for
all \(p_j\) in that size. Both norms converge to the \(S_{p_0}\)
norm, giving the reverse inequality. Compactness of the interval
of reciprocals proves the uniform assertion.

\subsection{Exact value at four}
The reduction to scalar blocks at \(p=4\) follows from
Arhancet's result for all two-by-two Schur symbols
\cite[Section~3]{arh}. Amplifying a Schur symbol can change
its norm in general \cite{hst,arh}. We give a direct reduction
for this symbol that also identifies the scalar extremum.

\begin{prop}\label{prop:four}
Let \(t\) be the positive root of \(t^3+4t^2+3t-1=0\).
Then
\begin{equation}\label{four}
 K_{4/3}^4=K_4^4=\frac{t^2+6t+7}{7+2t-2t^2}.
\end{equation}
\end{prop}
\begin{proof}
Write \(Y=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)\)
in blocks with the lower right block deleted by \(Q_P\), and put
\(F=\|Y\|_4^4,\ F_0=\|Q_PY\|_4^4\). Let
\[
 u=\|A^*B\|_2,\quad v=\|AC^*\|_2,\quad
 w=\|C^*D\|_2,\quad z=\|BD^*\|_2 .
\]
Expansion of \(\tr\big((Y^*Y)^2\big)\) gives
\begin{align*}
 F_0&=\|A\|_4^4+\|B\|_4^4+\|C\|_4^4+2u^2+2v^2,\\
 F-F_0&=\|D\|_4^4+2w^2+2z^2+4\Re\tr A^*BD^*C .
\end{align*}
Set \(x=\sqrt{uv},\,y=\sqrt{wz},\,b=\sqrt{\|B\|_4\|C\|_4}\).
The absolute value of the trace in the last term is at most
\(\min(uw,vz)\le xy\) by the two cyclic groupings. Also
\(x\le b\|A\|_4,\ y\le b\|D\|_4\). If \(b=0\) the mixed term
vanishes. Otherwise
\[
 F_0\ge (x/b)^4+2b^4+4x^2,\qquad
 F-F_0\ge (y/b)^4+4y^2-4xy.
\]
Both right sides hold with equality for scalar blocks
\(A=x/b,\ B=C=b,\ D=-y/b\). When \(F<F_0\), reducing \(F_0\)
and reducing \(F-F_0\) to these bounds can only increase
\(F_0/F\), since the scalar denominator is positive.
Thus the scalar supremum suffices.

Normalize \(b=1\) and write \(A=a,\ D=-d\), \(a,d\ge0\).
At fixed \(a\), minimizing the denominator requires
\(a=d^3+2d\). Put \(t=d^2\), \(T=t(t+2)^2\), and
\[
 U=T^2+4T+2,\qquad V=3t^2+4t .
\]
We must maximize \(V/U\) on \([0,\infty)\), since the ratio
is \(U/(U-V)\). Direct multiplication gives
\[
 V'U-VU'=-4(t+1)^3(3t+2)(t^3+4t^2+3t-1).
\]
The cubic has one positive root, where \(T=t+1\).
Substitution proves \eqref{four}. Bisection of the cubic gives
\(0.24697960371746<t<0.24697960371748\).
Substitution with outward bounds gives the enclosure in
Theorem~\ref{th:diag}, completing its proof.
\end{proof}

\subsection{An explicit interval of failure}
\begin{prop}\label{prop:witness}
Let $1\le q<p<\infty$.
Put $a=112^{1/4}$, $v=q/p$ and $r=1/v$. If $p\ge4$ or $q\le4/3$, then
\[
 \boxed{\displaystyle \frac{L_{p,q}}{r}
       \ \ge\ \frac{3+\sqrt{9+4v^2}}{2a}.}
\]
Thus $L_{p,q}>r$ whenever $v>\sqrt{a(a-3)}=0.90749428\ldots$
in these ranges. In particular, $L_{4,q}>4/q$ for $40/11\le q<4$.
\end{prop}
\begin{proof}
Conjugating $Z$ by a diagonal unitary gives $Y=\mat{3}{1}{1}{-1}$.
At $c\,\operatorname{diag}(1,0)$ with $0<c<1$, the signed power map on
self-adjoint directions has derivative $rc^{r-1}D_v$, where
\[
 D_v\mat{x}{z}{\bar z}{d}=\mat{x}{vz}{v\bar z}{0}.
\]
The diagonal coefficients follow by scalar differentiation. The off-diagonal
coefficient before division is the divided difference $c^r/c$.
The polynomial approximation argument of Section~\ref{sec:dd}
applies for every $r>1$ since $\phi_r$ is continuously differentiable.
The base point is interior to the ball, so every self-adjoint
direction is admissible for sufficiently small increments.
For any unit vector $u$ put $G=uu^*$. Then $\tr(GD_vY)=\tr(YD_vG)$.
If $p\ge4$, use $Y$ as the direction and $G$ as the dual test,
since $\|Y\|_p\le a$ and $\|G\|_{q'}=1$.
If $q\le4/3$, interchange the tests, since $\|G\|_p=1$ and
$\|Y\|_{q'}\le a$, including $q'=\infty$ when $q=1$.
In both cases Schatten duality gives
\[
 L_{p,q}a\ge rc^{r-1}|u^*D_v(Y)u|.
\]
Let $c\uparrow1$ and take a top eigenvector of $D_v(Y)$.
Its top eigenvalue is $(3+\sqrt{9+4v^2})/2$.
The resulting lower bound for $L_{p,q}/r$ exceeds one precisely
when $v^2>a(a-3)$. For $v\ge10/11$
the choice $u=(11,3)^T/\sqrt{130}$ already gives
$(363+66v)/130\ge423/130>a$, as $423^4-112\cdot130^4=27\,267\,041$.
\end{proof}

\begin{ex}\label{ex:finite}
For $p=4$, $q=15/4$, Proposition~\ref{prop:witness} gives
$L_{4,15/4}>1.07182$. The following finite pair also exceeds
the scalar constant. Write $a=112^{1/4}$,
$Y=\left(\begin{smallmatrix}3&1\\1&-1\end{smallmatrix}\right)$,
$h=10^{-15}$, $r=16/15$, and take
\[
 A=\mat{1}{0}{0}{0},\qquad B=A-hY=\mat{1-3h}{-h}{-h}{h}.
\]
Both matrices are positive semidefinite. Indeed $\det B=h-4h^2>0$
and $\tr B=1-2h$. Their $S_4$ norms are at most one, and
$\|A-B\|_4=ha$. Simultaneous unitary conjugation can replace $Y$
with $Z$, so that both inputs have Gaussian integer entries after
multiplication by $10^{15}$. The norm comparison uses the displayed scale.
We claim that
\[
 \boxed{\displaystyle
 \frac{\|M_{4,15/4}(A)-M_{4,15/4}(B)\|_{15/4}}{\|A-B\|_4}
 >\frac{452}{130\cdot112^{1/4}}>1.0687>\frac{16}{15}.}
\]
\end{ex}
\begin{proof}
Let $\lambda_+>\lambda_-$ be the eigenvalues of $B$ and put
$\delta=\lambda_+-\lambda_-$. Squaring positive quantities gives
\[
 1-4h<\delta=\sqrt{(1-4h)^2+4h^2}<1-4h+4h^2.
\]
Thus $1-3h<\lambda_+<x=1-3h+2h^2$ and $0<\lambda_-<h$.
For $w=(11,3)^T$, write $m_-$ for the squared length of its
projection onto the lower eigenvector. Since $w^*Bw=121-420h$,
\[
 m_-=\frac{130\lambda_+-(121-420h)}{\delta}
 >\frac{9+30h}{1-4h+4h^2}>9+66h .
\]
The last inequality follows after clearing the denominator, with
remainder $12h^2(19-22h)$.
Concavity of $s^{1/15}$ and the tangent at one give
$\lambda_+^r\le x(1-(1-x)/15)=U$. Also $\lambda_-^r<h/10$.
Since $U>h/10$,
\begin{align*}
 w^*B^r w
 &=(130-m_-)\lambda_+^r+m_-\lambda_-^r\\
 &\le (121-66h)U+(9+66h)h/10 < 121-452h.
\end{align*}
Indeed, subtracting the middle upper bound from $121-452h$
gives $h(9-16456h+8316h^2-2552h^3+528h^4)/30>0$.
As $w^*A^rw=121$ and $\|w\|^2=130$, the operator norm of
$A^r-B^r$ exceeds $452h/130$. The Schatten $15/4$-norm dominates
this norm. Dividing by $ha$ gives the first strict inequality.
The last two comparisons follow by taking fourth powers.
\end{proof}

\section{Hilbert space, scope and checks}\label{sec:infty}

The constants defined over all finite sizes coincide with those
on the Schatten classes of an infinite-dimensional Hilbert space.
Indeed, approximate each input by its singular value truncations.
A pair of finite-rank inputs acts between common finite-dimensional
subspaces and the truncations preserve the ball constraint.
Under operator norm convergence, polar powers converge in
operator norm by the self-adjoint dilation and continuous
functional calculus. Each fixed singular value of a difference
therefore converges. The right sides of the norm estimates
converge by convergence of the inputs in \(S_p\). Passing first
to each finite prefix and then to the full sum gives the bounds.
Conversely every finite pair embeds isometrically. The same
argument by finite-rank approximation applies to the corner norm,
using finite subspaces invariant under \(P\) and containing the
domains and ranges of the finite-rank tests. In \eqref{pair} for
compact self-adjoint \(A,B\) and bounded \(X\), one compresses
\(X\) between the finite spectral subspaces of the truncations
enlarged by their images under \(X\) and \(X^*\) as needed.

Several constant problems remain. In \(p<q<2p\) with
\(1/p+1/q>1\), the example in Section~\ref{sec:opposite} gives
a strict lower bound in part of the region. Even there we do
not know the exact constant. The paired estimate \eqref{pair}
breaks down below power two, and \eqref{jumplim} gives a limit
with \(p/q\downarrow1\). Exact constants remain to be
determined in parts of \(q<p<2q\) on the same side of two. For $p>2$ it remains to determine
$\inf\{q\in[1,p): L_{p,q}>p/q\}$.
At $p=4$ Theorem~\ref{th:lip} and Proposition~\ref{prop:witness}
place this infimum between $2$ and $4\sqrt{a(a-3)}$, where
$a=112^{1/4}$. 

The twelve checks in the ancillary files cover both kernel identities,
the prefix comparison, the perturbation at an interior pair of
exponents, Example~\ref{ex:jensen}, the layer calculation,
the divided difference formulas, the index counts in the
multiplier estimate, and the algebraic norm in \eqref{four}. The script \texttt{check\_corner.py}
also checks the rational inequalities in Example~\ref{ex:finite}.
Reproduction instructions are in \texttt{anc/README.txt}. The proofs above are independent
of the computations.

\section*{Contributions and AI assistance}
Rui Hao directed the research on Mazur maps between Schatten classes and selected the questions studied here.

ChatGPT and Codex assisted with the proofs, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}